\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[width=155mm,height=241mm,centering,footskip=11mm]{geometry}
\usepackage[hidelinks,unicode]{hyperref}
\hypersetup{pdftitle={The sharp Erd\H{o}s--Hajnal exponent for the five-vertex path},
  pdfauthor={Peiwei Wu and Qian Peng},
  pdfsubject={Weighted fractional coloring of graphs with no induced five-vertex path}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\st}{\mathcal I}
\newcommand{\cl}{\mathcal K}
\newcommand{\RR}{\mathbb R}
\newcommand{\eh}{Erd\H{o}s--Hajnal}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\newcommand{\arxiv}[1]{\href{https://doi.org/10.48550/arXiv.#1}{arXiv:#1}}
\title{The sharp Erd\H{o}s--Hajnal exponent\\for the five-vertex path}
\author{Peiwei Wu \and Qian Peng\thanks{Corresponding author: \texttt{qianpeng@student.unimelb.edu.au}}}
\date{December 28, 2026}
\begin{document}
\maketitle

\begin{abstract}
Every $n$-vertex graph $G$ with no induced five-vertex path satisfies
$n\le\alpha(G)\omega(G)^2$. Thus $G$ has a clique or stable set of size
at least $n^{1/3}$, and stable blow-ups of complements of triangle-free
graphs show that the exponent is best possible. For arbitrary nonnegative
real vertex weights $b$, we construct a fractional coloring covering
$b_v^2$ at each $v$ at cost at most the square of the maximum clique
weight. The construction splits demands over pairs of missed clique
vertices. It also determines which coverages on a maximum-weight clique
can be guaranteed from its weights alone.
\end{abstract}

\section{Introduction}

How large a clique or stable set must occur in an $n$-vertex graph
with no induced path on five vertices? In December 2023, Nguyen,
Scott and Seymour \cite{NSS} proved that some positive power of $n$
always suffices, settling the \eh{} conjecture for this path.
We determine the largest possible power.

All graphs are finite and simple. We write $|G|=|V(G)|$, and say that
$G$ is $H$-free if it has no induced subgraph isomorphic to $H$.
Write $P_t$ and $C_t$ for the path and cycle on $t$ vertices.
Let $\st(G)$ and $\cl(G)$ denote the families of stable sets and
cliques of $G$, respectively, both including the empty set.
For a nonnegative weight vector $w$, put $w(S)=\sum_{v\in S}w_v$ and
\[
  \alpha_w(G)=\max_{I\in\st(G)}w(I), \qquad
  \omega_w(G)=\max_{Q\in\cl(G)}w(Q).
\]
We omit subscripts for unit weights. A fractional coloring gives a
weight $\lambda_I\ge0$ to each stable set $I$. Its cost is
$\sum_I\lambda_I$, and its coverage at $v$ is $\sum_{I\ni v}\lambda_I$.
The minimum cost for coverage at least one everywhere is $\chi_f(G)$.

\begin{theorem}\label{thm:color}
For every $P_5$-free graph $G$ and every $b\in\RR_{\ge0}^{V(G)}$
there is a fractional coloring of $G$ satisfying
\[
  \sum_{I\ni v}\lambda_I\ge b_v^2\quad(v\in V(G)),\qquad
  \sum_{I\in\st(G)}\lambda_I\le\omega_b(G)^2 .
\]
Consequently, for every $a,b\in\RR_{\ge0}^{V(G)}$,
\begin{equation}\label{eq:weighted}
  \sum_{v\in V(G)}a_v b_v^2\le\alpha_a(G)\,\omega_b(G)^2 .
\end{equation}
\end{theorem}

In particular, $\chi_f(G)\le\omega(G)^2$. With both weights equal
to one, \eqref{eq:weighted} gives
\begin{equation}\label{eq:unit}
  |G|\le\alpha(G)\omega(G)^2\le h(G)^3,\qquad
  h(G)=\max\{\alpha(G),\omega(G)\}.
\end{equation}
Thus $h(G)\ge n^{1/3}$ for every order $n\ge1$. For $|H|\ge3$, define
\[
 c_*(H)=\inf_{\substack{G\ \text{$H$-free}\\ |G|\ge2}}
                  \frac{\log h(G)}{\log |G|}.
\]
Erd\H{o}s and Hajnal \cite{EH} asked whether $c_*(H)>0$ for every such $H$.

\begin{theorem}\label{thm:sharp}
We have $c_*(P_5)=c_*(\overline{P_5})=1/3$.
For every integer $k\ge12$ there is a $P_5$-free graph $G_k$ with
\[
    |G_k|=256k\,2^{3k},\qquad h(G_k)\le512k\,2^k .
\]
Moreover, for each $0\le d<2$ both $|G|/(\alpha(G)\omega(G)^d)$
and $\chi_f(G)/\omega(G)^d$ are unbounded on nonempty $P_5$-free graphs.
\end{theorem}

\paragraph{Previous bounds.}
Nguyen \cite[Theorems 1.4 and 1.7]{fractional} proved
$|G|\le\alpha(G)\omega(G)^d$ and $\chi_f(G)\le\omega(G)^d$
for some absolute $d$. After Theorem 1.4 he suggested that $d=2$
might suffice and noted the obstruction from complements of triangle-free
Ramsey graphs. We obtain this power with constant one. Nguyen also
proved a polynomial bound for ordinary coloring \cite[Theorem 1.3]{integral}
and the \eh{} property for every fixed path \cite[Theorem 1.2]{paths}.
For the five-cycle, Chudnovsky, Scott, Seymour and Spirkl \cite{CSSS}
proved positivity of $c_*(C_5)$.

Chen, Wu and Xu \cite[Theorem 1.2]{CWX} proved an integral bound
for graphs excluding both $P_5$ and $C_5$. For nonnegative integer demands $b_v^2$
they use at most $\omega_b(G)^2$ colors, disjointly on edges.
Theorem~\ref{thm:color} allows five-cycles and real demands in the
fractional problem.

For nonnegative integer $b$, Peng and Wu \cite[Theorem 1.1]{PW} assign each
vertex $b_v^2$ distinct colors from prescribed lists within a common
palette of $\omega_b(G)^2$ ordered pairs, disjointly on edges.
Unit weights give the ordinary bound conjectured in \cite{CKS},
stated as \cite[Conjecture 1.2]{CWX}. This companion result also
implies Theorem~\ref{thm:color}. For rational $b$, clear denominators
by $D$ and give each color class mass $D^{-2}$. For real $b$, take
a convergent subsequence of the colorings for rational approximations,
using the bounded costs and finiteness of $\st(G)$.

\paragraph{Two indices.}
Our direct proof works one row at a time. Fix a maximum-weight
clique $Q$. In the row of vertices missing $i\in Q$, split each demand
$b_v$ among the vertices $j\in Q$ missed by $v$. A single split has
to respect the budget $b_j$ on every clique. Modules let us pass just
the largest unmet clique demand from each part to the next step.
Squaring the pieces costs a factor in Cauchy--Schwarz. The same
missed vertices index the rows containing $v$, so summing over rows
recovers exactly that factor. Section~\ref{sec:converse} shows why
even the sharp unweighted exponent forces the two-weight inequality.

\section{Splitting weights over modules}\label{sec:allocation}

A set $S\subseteq V(F)$ is a \emph{module} of $F$ if each vertex
outside $S$ is adjacent to every vertex of $S$ or to none of them.
We allow singletons and the entire vertex set. Two disjoint nonempty
modules are complete or anticomplete to one another, by uniformity
on both sides.

Suppose each vertex $v$ must distribute a demand $d_v$ among labels
available at $v$. Each label has a budget that bounds the amount it
receives on \emph{each clique}. In particular, the full budget may
be reused on anticomplete sets. Summing over a clique gives the
necessary condition \eqref{eq:cut} below. The main point is to make
a single choice that works for all cliques simultaneously.

\begin{lemma}[Allocation]\label{lem:allocation}
Let $F$ be a graph with vertex demands $d_v\ge0$. Each label $j$ in
a finite set $J$ has a budget $c_j\ge0$ and is available on a set
$S_j\subseteq V(F)$. Suppose every connected component of $F[S_j]$
is a module of $F$, for every $j\in J$. If
\begin{equation}\label{eq:cut}
 d(C)\le\sum_{j:\,S_j\cap C\ne\varnothing}c_j
       \qquad(C\in\cl(F)),
\end{equation}
then there are numbers $x_{vj}\ge0$, zero for $v\notin S_j$, such that
\begin{equation}\label{eq:alloc}
 \sum_{j\in J}x_{vj}=d_v\quad(v\in V(F)),\qquad
 \sum_{v\in C}x_{vj}\le c_j\quad(C\in\cl(F),\ j\in J).
\end{equation}
\end{lemma}

For example, let $F$ be the path $y,z,w,t$ with unit demands.
Give two labels unit budgets, the first available everywhere and the
second only on $\{z,w\}$. Every edge meets both supports, so
\eqref{eq:cut} holds. The endpoints $y,t$ must each use one unit of
the first label. The edges $yz,wt$ force $z,w$ to use the second
label entirely, exceeding its budget on $zw$. Here $y$ distinguishes
the two vertices of the second support. This example explains the
module hypothesis.

We will use the following divisible form of Hall's condition when
the graph is a complete join of smaller graphs.

\begin{lemma}[Divisible supplies]\label{lem:flow}
Let finitely many recipients $i$ have demands $r_i\ge0$ and finitely
many suppliers $j$ have capacities $c_j\ge0$. Write $N(I)$ for the
suppliers allowed to serve at least one recipient in $I$. If
\begin{equation}\label{eq:hall}
 \sum_{i\in I}r_i\le\sum_{j\in N(I)}c_j
          \qquad\text{for every set $I$ of recipients},
\end{equation}
there are nonnegative shipments $t_{ij}$ on allowed pairs, zero
elsewhere, with $\sum_j t_{ij}=r_i$ and $\sum_i t_{ij}\le c_j$.
\end{lemma}

\begin{proof}
Subject to the demand and capacity upper bounds, maximize the total
shipped. The feasible set is compact and contains zero. If any
recipients are undersupplied, start from all of them. From a recipient
follow every allowed pair to its supplier, and from a supplier follow
every positive shipment to its recipient. If this reaches a supplier
with spare capacity, take a simple path to it. Increase shipments
on the forward steps and decrease them on the reverse steps by a
common sufficiently small positive amount. Internal balances are
unchanged and the total increases, a contradiction.

Thus every reached supplier is full and ships only to reached
recipients. For the set $I$ of reached recipients the reached
suppliers are exactly $N(I)$. Their total capacity equals the amount
received by $I$, strictly below its demand. This contradicts
\eqref{eq:hall}.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:allocation}]
First split each label into one copy on each component of its support,
giving each copy the original budget. A clique meets at most one such
component. Thus its right side in \eqref{eq:cut} is unchanged, and
summing the columns for the copies recovers \eqref{eq:alloc} for the
original label. It suffices to prove the lemma when all supports are
modules. In this assertion we allow disconnected modules.

We induct on $|F|$, discarding empty supports. There is nothing to do
on the empty graph. For a single vertex \eqref{eq:cut} allows us to
draw its demand from the available budgets. If $F$ is disconnected,
apply induction in each component, intersecting the supports with the
component and keeping their budgets. A module intersected with an
induced subgraph is a module there. Every nonempty clique belongs to
one component, so the resulting allocations combine.

Suppose now that $F$ is connected and has at least two vertices.
We describe a partition into nonempty proper modules $V_1,\ldots,V_s$.
A label is \emph{local} to $V_i$ if $S_j\subseteq V_i$. We call the
remaining labels \emph{shared}. In both partitions below each shared
support is a union of parts.

\smallskip
\noindent\emph{If $\overline F$ is disconnected,} take its components
as the parts. They are pairwise complete in $F$. A module meeting two
parts contains every part it meets. Indeed, modules are preserved by
complementation. In $\overline F$, any vertex of a met part outside
the module misses a vertex of the module in another part, so misses the
whole module. A partially met part would therefore be disconnected
in $\overline F$.

\smallskip
\noindent\emph{If $\overline F$ is connected,} take the inclusion-maximal
nonempty proper modules of $F$. They cover $V(F)$ since singletons
are modules. Suppose two distinct ones $A,B$ intersect. Their union
is a module because the two adjacencies of any outside vertex agree
on the intersection. Maximality gives $A\cup B=V(F)$. Both differences
are nonempty. Each vertex of $A\setminus B$ is uniform on $B$, and
each vertex of $B\setminus A$ is uniform on $A$. Hence all adjacencies
between the differences are equal, and this common value also holds
between either difference and $A\cap B$. This disconnects $F$ or
$\overline F$, a contradiction. Thus the parts are disjoint. Every
proper nonempty module lies in one of them, so every shared support
is all of $V(F)$.

\smallskip
Write $L_i$ for the labels local to $V_i$ and $J_0$ for the shared
labels. The shared budget needed in part $i$ is the largest local deficit
\begin{equation}\label{eq:deficit}
 r_i=\max_{C\in\cl(F[V_i])}
       \left(d(C)-\sum_{\substack{j\in L_i\\S_j\cap C\ne\varnothing}}c_j\right).
\end{equation}
The empty clique gives $r_i\ge0$. Keep the local labels of $V_i$ and
add one auxiliary label supported on all of $V_i$ with budget $r_i$.
By \eqref{eq:deficit}, condition~\eqref{eq:cut} holds on $F[V_i]$
for these labels. Apply induction and denote the auxiliary allocation
at $v\in V_i$ by $u_v$. We know $u(C)\le r_i$ on each clique of
$F[V_i]$. The sum $u(V_i)$ may be larger.

We distribute this auxiliary allocation among the shared labels.
For any index set $I$ whose parts are pairwise complete in $F$, choose
in each part a clique attaining \eqref{eq:deficit}. Their union is a
clique. Apply \eqref{eq:cut} to the union and subtract the local budgets
counted there. This gives
\begin{equation}\label{eq:parts}
 \sum_{i\in I}r_i\le
 \sum_{\substack{j\in J_0\\V_i\subseteq S_j\ \text{for some }i\in I}}c_j .
\end{equation}
An empty maximizing clique causes no problem, since including its
part on the right can only increase the sum.

If $\overline F$ is disconnected, \eqref{eq:parts} holds for every
$I$. Lemma~\ref{lem:flow} gives $t_{ij}\ge0$ for $j\in J_0$,
zero unless $V_i\subseteq S_j$, with row sums $r_i$ and column
sums at most $c_j$. If $\overline F$ is connected, write
$T=\sum_{j\in J_0}c_j$. All shared supports are full. For $T>0$ set
$t_{ij}=r_i c_j/T$. If $T=0$, \eqref{eq:parts} on single parts
forces every $r_i$ to vanish, so set $t_{ij}=0$. In either case we have
$\sum_{j\in J_0}t_{ij}=r_i$ for each $i$, and the column bounds are
\[
  \sum_{i\in I}t_{ij}\le c_j
  \quad\text{whenever the parts indexed by $I$ are pairwise complete}.
\]
In the proportional case this follows from $\sum_{i\in I}r_i\le T$.

For $v\in V_i$ keep its local allocations and replace $u_v$ by
$x_{vj}=u_v t_{ij}/r_i$ for $j\in J_0$ if $r_i>0$. If $r_i=0$,
the singleton bound gives $u_v=0$ and all replacements are zero.
The row sums preserve each demand. A clique draws at most $t_{ij}$
from label $j$ in part $i$, and the parts it meets are pairwise
complete because they are modules. The last display bounds the total
draw by $c_j$. This proves \eqref{eq:alloc}.
\end{proof}

\section{Coloring by ordered pairs}\label{sec:color}

Fix a clique $Q$ in $G$ and put
\[
 R(v)=\{i\in Q:iv\notin E(G)\},\qquad B_i=\{v:i\in R(v)\}.
\]
Since $G$ has no loops, $R(i)=\{i\}$ for $i\in Q$, and $i$ is
isolated in $G[B_i]$. We call $B_i$ the row indexed by $i$.
Within this row, label $j$ is available on $B_i\cap B_j$.

The next lemma adapts the observation about homogeneous sets in
Chen, Wu and Xu \cite[Lemma 3.5]{CWX}. There the exclusion of $C_5$ also gives
comparability of certain sets of nonneighbors. To see what changes
when five-cycles are allowed, consider the cycle $v,x,u,w,y,v$.
The nonadjacent neighbors $x,y$ of $v$ miss different singletons
in $\{u,w\}$. These sets are incomparable. The component assertion
still holds and suffices for Lemma~\ref{lem:allocation}.

\begin{lemma}\label{lem:path}
If $G$ is $P_5$-free, then for all $i,j\in Q$ each component of
$G[B_i\cap B_j]$ is a module of $G[B_i]$.
\end{lemma}

\begin{proof}
For $i=j$ this holds for components of the entire row. Otherwise let
$D$ be a component of $G[B_i\cap B_j]$. The rest of the intersection
is anticomplete to $D$. Suppose some $y\in B_i\setminus B_j$ has both
a neighbor and a nonneighbor in $D$. Then $y\ne i$, since $i$ is
isolated in its row. By connectedness there is an edge $zz'$ of $D$
with $yz$ present and $yz'$ absent. The vertices
\[
                         i,\ j,\ y,\ z,\ z'
\]
are distinct, since neither $i$ nor $j$ lies in the intersection and
$j\notin B_i$. They form an induced path in this order. Indeed, $i$
misses the last three vertices, $j$ misses the last two, and $y$
misses $z'$. This contradicts the hypothesis.
\end{proof}

The example after Lemma~\ref{lem:allocation} can occur on a row of
a maximum clique in a general graph. Take the six vertices
$i,j,y,z,w,t$ with precisely the edges $ij,jy,yz,zw,wt,tj$.
With unit weights, $Q=\{i,j\}$ is a maximum clique. Its row $B_i$
consists of $i$ and the path $y,z,w,t$, and $B_i\cap B_j=\{z,w\}$.
The allocation fails on this row even though all clique inequalities
hold. Lemma~\ref{lem:path} is the only place in the coloring argument
where we use the forbidden path.

\begin{proof}[Proof of Theorem~\ref{thm:color}]
We induct on $|G|$. If $W=\omega_b(G)=0$, all demands vanish.
Otherwise fix any maximum-weight clique $Q$. Discard vertices of
weight zero, including any in $Q$. They require no coverage, and the
remaining clique still has weight $W$. We color outside $Q$ first.

For a clique $C$ disjoint from $Q$ let $U(C)=\bigcup_{v\in C}R(v)$.
Since $C\cup(Q\setminus U(C))$ is a clique, $b(C)+W-b(U(C))\le W$.
In particular,
\begin{equation}\label{eq:replace}
 b(C)\le b(U(C)),\qquad s_v:=b(R(v))\ge b_v>0\quad(v\in V(G)\setminus Q).
\end{equation}

Fix $i\in Q$ and put $A_i=B_i\setminus Q$. Apply
Lemma~\ref{lem:allocation} on $G[A_i]$ with demands $b_v$, labels
$j\in Q$, budgets $b_j$ and supports $A_i\cap A_j$.
Lemma~\ref{lem:path} still applies after deleting the isolated
vertex $i$ of its row. The labels meeting a clique $C$ in this row
are precisely $U(C)$, so \eqref{eq:replace} gives \eqref{eq:cut}.
Extending each column $x^{ij}$ by zero off its support, we have
\begin{equation}\label{eq:columns}
 \sum_{j\in R(v)}x^{ij}_v=b_v\quad(v\in A_i),\qquad
 \omega_{x^{ij}}(G[A_i\cap A_j])\le b_j\quad(i,j\in Q).
\end{equation}

For each ordered pair $(i,j)\in Q^2$, including $i=j$, apply
induction on $G[A_i\cap A_j]$ with weights $x^{ij}$. This graph
omits $Q$, even when $i$ is isolated in $G$. Pad the cost to $b_j^2$
with the empty set and multiply all masses by $b_i/b_j$.
The pair now has mass $b_i b_j$, and the total mass is $W^2$.

For $v\in V(G)\setminus Q$ and $i\in R(v)$, Cauchy--Schwarz gives
\[
 b_v^2=\left(\sum_{j\in R(v)}x^{ij}_v\right)^2
         \le s_v\sum_{j\in R(v)}\frac{(x^{ij}_v)^2}{b_j}.
\]
The same set $R(v)$ indexes the rows containing $v$. Thus the coverage
at $v$ is at least
\[
 \sum_{i\in R(v)}b_i\sum_{j\in R(v)}\frac{(x^{ij}_v)^2}{b_j}
       \ \ge\ \sum_{i\in R(v)}b_i\frac{b_v^2}{s_v}
       \ =\ b_v^2 .
\]
Every stable set for $(i,j)$ can now take either endpoint. Insert
$i$ throughout the pair, including in the padding. The coverage at
$i\in Q$ is $b_i W\ge b_i^2$, completing the induction.
Multiplying coverages by $a_v$ and summing gives
\[
 \sum_{v\in V(G)}a_v b_v^2
    \le \sum_{I\in\st(G)}\lambda_I a(I)
    \le \alpha_a(G)\sum_{I\in\st(G)}\lambda_I
    \le \alpha_a(G)\omega_b(G)^2 .\qedhere
\]
\end{proof}

\paragraph{Prescribing clique coverages.}
Fix the weights on a clique $Q$ and put $W=b(Q)$. Which exact
coverages $t_i$ on $Q$ can we guarantee in every $P_5$-free graph
in which $Q$ has maximum weight? At cost at most $W^2$, with
coverage at least $b_v^2$ everywhere, the exact conditions are
\[
 t_i\ge b_i^2\quad(i\in Q),\qquad
 t(S)\le W^2-b(Q\setminus S)^2\quad(S\subseteq Q).
\]
Indeed, pair $(i,j)$ can supply mass $b_i b_j$ to its endpoints.
The supply available to $S$ is exactly the right side. Apply
Lemma~\ref{lem:flow} with demands $t_i$. Split each pair's coloring
in the shipped proportions, inserting the corresponding endpoint in
each portion. Leave any unshipped mass without a clique vertex.
Pairs of zero mass are unused, and the singleton upper bound forces
$t_i=0$ if $b_i=0$.

For necessity, add mutually nonadjacent vertices $v_S$ for all
$S\subseteq Q$, with neighborhood $S$ and weight $b(Q\setminus S)$.
The clique $Q$ remains maximum. This split graph is $P_5$-free
since the first and last edges of an induced $P_5$ would each meet
$Q$ and have no edge between them. The clique $S\cup\{v_S\}$
needs mass at least $t(S)+b(Q\setminus S)^2$.

The guarantee concerns one chosen clique. On $C_5$ with unit weights,
coverage two at both ends of every edge would require total coverage
ten, whereas cost four gives at most eight.

\paragraph{Equality in the weighted bound.}
Let $G$ be $P_5$-free. For any clique $Q$ of maximum $b$-weight $W$,
insert the endpoint of larger $a$-weight in each pair, breaking ties
arbitrarily. This gives
\[
 \sum_{v\in V(G)\setminus Q}a_v b_v^2+
 \sum_{i,j\in Q}b_i b_j\max\{a_i,a_j\}\le\alpha_a(G)W^2 .
\]
The diagonal terms recover the contribution of $Q$ in
\eqref{eq:weighted}. For unit weights we obtain the stronger bound
$|G|\le(\alpha(G)-1)\omega(G)^2+\omega(G)$.

If $\alpha_a(G)W=0$, both sides of \eqref{eq:weighted} vanish.
Otherwise put $D=\{v:a_v b_v>0\}$. Equality in \eqref{eq:weighted}
holds exactly when $D$ is stable, $a(D)=\alpha_a(G)$ and $b_v=W$
throughout $D$. Indeed, on each component $H$ of $G[D]$ containing
an edge, a maximum-weight clique has at least two vertices, so the
off-diagonal terms give strict inequality. Sum over components using
$\omega_b(H)\le W$ and $\sum_H\alpha_a(H)=\alpha_a(G[D])\le\alpha_a(G)$.
For stable $D$ use $\sum_{v\in D}a_v b_v^2\le a(D)W^2$.

\section{Sharpness}\label{sec:sharp}

The complement of a triangle-free graph has stability number at most
two, so it is $P_5$-free. This is the example suggested by Nguyen
\cite{fractional} for the off-diagonal problem. To balance the two
parameters, we increase the stability number by a stable blow-up
while keeping the clique number fixed.

For this purpose it suffices to have a triangle-free graph on $m^2$
vertices with stability number $O(m\log m)$. This is the classical
local lemma scale for the Ramsey lower bound \cite{Spencer}. Kim's
theorem \cite{Kim} gives the stronger order $O(m\sqrt{\log m})$.
We give explicit estimates to keep Theorem~\ref{thm:sharp}
self-contained. In fact, at the same orders we can replace $512$
by $32$ and allow every integer $k\ge1$.

\begin{lemma}\label{lem:ramsey}
Let $k\ge12$ be an integer, $m=2^k$, $N=m^2$ and $r=256km$.
There exists a triangle-free graph $T$ on $N$ vertices with
$\alpha(T)<r$.
\end{lemma}

\begin{proof}
We recall the variable form of the Lov\'asz local lemma. Suppose
finitely many events are each determined by a subset of a family of
independent variables. For each event $A$ let $D(A)$ consist of the
other events sharing a variable with $A$. If numbers $0<x_A<1$ satisfy
\begin{equation}\label{eq:lll}
 \Pr(A)\le x_A\prod_{B\in D(A)}(1-x_B)
\end{equation}
for every $A$, then all events can be avoided simultaneously.

Indeed, let $E_S$ denote the avoidance of the events in $S$. Induct on
$|S|$ to show $\Pr(E_S)>0$ and $\Pr(A\mid E_S)\le x_A$ for $A\notin S$.
The empty case follows from \eqref{eq:lll}. For nonempty $S$, first
remove one event and apply both induction bounds to obtain positivity.
Put $S_1=S\cap D(A)$ and $S_0=S\setminus S_1$. Independence from
the joint event $E_{S_0}$ gives
\[
 \Pr(A\mid E_S)
   \le \frac{\Pr(A)}{\Pr(E_{S_1}\mid E_{S_0})}
   \le \frac{\Pr(A)}{\prod_{B\in S_1}(1-x_B)}
   \le x_A .
\]
For the middle inequality, expose the avoidances in $S_1$ in order.
Each factor conditions on fewer than $|S|$ events. If $S_1$ is empty,
the denominator is one.

We prove a stronger estimate. For any integer $k\ge1$ put
\[
   m=2^k,\qquad M=4m,\qquad L=M^2,\qquad t=8kM .
\]
We construct a triangle-free graph on $L$ vertices with stability
number less than $t$. This implies the lemma by restriction to $m^2$
vertices, since $t=32km$. We have $t\le L$ by $2k\le2^k$.
For $k=1$ a single edge and $L-2$ isolated vertices suffice as $t=L$.

For $k\ge2$ choose edges independently with probability $p=1/(4M)$.
The events to avoid are triangles on triples and stable sets on
$t$-sets. Assign them $x_\triangle=2p^3$ and $x_I=m^{-t}$,
respectively. By the binomial theorem,
$\binom Lt(t/L)^t\le(1+t/L)^L\le e^t$, so
\[
 \binom Lt x_I\le\left(\frac{eL}{tm}\right)^t
   =\left(\frac{e}{2k}\right)^t\le(3/4)^t<1/16 .
\]
Each edge lies in at most $L$ triangles. For a triangle event
the sum of the neighboring values is at most
$6Lp^3+1/16=3/(32M)+1/16<1/2$. The product in \eqref{eq:lll}
is at least one minus this sum, giving the required bound $p^3$.

For a stable-set event $A$, count at most $L$ triangles per pair to get
\[
 2\sum_{B\in D(A)}x_B
 \le 4\binom t2 Lp^3+1/8
 \le t^2/(32M)+1/8=kt/4+1/8 .
\]
As $1-x\ge e^{-2x}$ for $0\le x\le1/2$, the right side of
\eqref{eq:lll} is at least $\exp(-19kt/20-1/8)$.
Here $\log 2<7/10$ by the first four terms of the exponential series.
On the other hand,
\[
 \Pr(A)=(1-p)^{t(t-1)/2}\le\exp(-t(t-1)/(8M))=\exp(-kt+k).
\]
Since $t\ge64$, we have $kt/20\ge k+1/8$.
This proves \eqref{eq:lll} and hence the estimate.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:sharp}]
Use the graph on $L$ vertices just constructed and let $F$ be
its complement. Then $\alpha(F)\le2$ and $\omega(F)<t$.
An induced $P_5$ would give a stable triple in positions $1,3,5$,
so $F$ is $P_5$-free.

Replace each vertex of $F$ by a stable set of size $t/2$.
Make two distinct parts complete to one another if the corresponding
vertices are adjacent in $F$, and anticomplete otherwise.
Call the graph $G_k$.
Two vertices from one part have identical open neighborhoods in every
induced subgraph containing both. In $P_5$ the open neighborhoods
\[
              \{2\},\quad \{1,3\},\quad \{2,4\},\quad
              \{3,5\},\quad \{4\}
\]
are distinct. Thus an induced $P_5$ in $G_k$ would project injectively
to one in $F$.

A clique uses at most one vertex per part, and a stable set projects
to a stable set and may fill each part it meets. Hence
$\omega(G_k)=\omega(F)$ and $\alpha(G_k)=(t/2)\alpha(F)$. Thus
\[
        |G_k|=Lt/2=256k\,2^{3k},\qquad h(G_k)\le t=32k\,2^k .
\]
For every $\varepsilon>0$ this gives
$h(G_k)/|G_k|^{1/3+\varepsilon}\to0$, since exponential growth
dominates any fixed power of $k$. Together with \eqref{eq:unit}
this proves $c_*(P_5)=1/3$. Complementation preserves $h$ and
exchanges the two forbidden graphs.

Before the blow-up, for every fixed $0\le d<2$,
\[
  \alpha(F)\omega(F)^d/|F|
  \le ((32k)^d/8)\,2^{-(2-d)k}\longrightarrow0 .
\]
Summing unit coverages gives $\chi_f(F)\ge |F|/\alpha(F)$, proving
both unboundedness assertions.
\end{proof}

The exponent does not specify the optimal logarithmic factor.
For instance, Kim's bound \cite{Kim} gives a triangle-free graph
on $N$ vertices with stability number $O(\sqrt{N\log N})$.
In its complement take stable parts of size $\sqrt{N\log N}$ rounded up.
This gives $h(G)=O((n\log n)^{1/3})$
for the resulting orders $n$. Consecutive orders have ratio tending
to one, so taking induced subgraphs gives the same upper bound for
every sufficiently large $n$.

\section{Recovering the weights from the exponent}\label{sec:converse}

There is a converse to the passage from \eqref{eq:weighted} to the
exponent. In a lexicographic product $G[H]$ each vertex of $G$ is
replaced by a copy of $H$, with edges between copies as in the
blow-up above. The quantities $|G|$, $\alpha(G)$ and $\omega(G)$
are multiplicative, by projection to the first factor and taking
optimal sets in the selected copies.

\paragraph{A product criterion.}
Let $C$ be a class closed under induced subgraphs and
lexicographic products, containing both graphs on two vertices.
For a real $s>0$, the bound $|G|\le h(G)^s$ throughout $C$
is equivalent to the existence of a \emph{common} pair $p,d\ge1$,
$p+d=s$, such that for every $G\in C$ and all $a,b\ge0$,
\[
          \sum_v a_v^p b_v^d\le\alpha_a(G)^p\omega_b(G)^d .
\]

One direction follows by taking unit weights. For the other,
associate to each nonempty $G\in C$ the closed interval of
$u\in[0,s]$ where
\[
 f_G(u)=u\log\alpha(G)+(s-u)\log\omega(G)-\log|G|\ge0 .
\]
It is nonempty by the bound on $h$. If two such intervals were
disjoint, one affine function would be decreasing and the other
increasing. A positive linear combination cancelling their slopes
would be negative everywhere, as seen at any point in the gap.
By compactness of $[0,s]$ we can perturb the coefficients to positive rationals
and clear denominators. But $r f_G+t f_H$ for positive integers $r,t$
is the function of a product of $r$ copies of $G$ and $t$ copies of
$H$, a contradiction. The intervals intersect pairwise and hence share
a point $p$ by compactness.
Testing the edgeless graph and the complete graph of order two gives
$p\ge1$ and $d:=s-p\ge1$, respectively.

Normalize $\alpha_a(G)=\omega_b(G)=1$, the case of a zero maximum
being immediate. For each integer $m\ge1$, give every word in the
$m$-fold lexicographic power of $G$ the two products of its letter weights. The two weighted
maxima remain one by the same projection argument. Partition the words
by letter counts into at most $(m+1)^{|G|}$ classes. On a class inducing
$F$ the two product weights are constant, say $A,B$. Hence
$A\alpha(F),B\omega(F)\le1$. The interval inequality for $F$ gives
$|F|A^pB^d\le1$. Summing over classes gives
\[
         \left(\sum_v a_v^p b_v^d\right)^m\le(m+1)^{|G|}.
\]
Take $m$-th roots and let $m$ tend to infinity.

\paragraph{The five-vertex path.}
The $P_5$-free class is closed under these products. Indeed, a
nonempty proper module of a path has an outside neighbor and so has size
at most two. In $P_5$ no two vertices have the same neighbors outside
the pair. Each copy meets an induced path in a module of that path.
Thus an induced $P_5$ lies in one copy or projects injectively.
For $s=3$ the graphs $F$ before the blow-up in Section~\ref{sec:sharp}
force $d\ge2$, since $\alpha(F)\le2$ and $|F|/\omega(F)^d$ is
unbounded for $d<2$. Hence $p=1$, $d=2$.

Finally \eqref{eq:weighted} recovers the coloring. For $W=\omega_b(G)>0$
put $x_v=b_v^2/W^2$. If $x$ were outside the convex hull of the
stable-set indicators, let $y$ be its nearest point there. We have
$y\le x$ coordinatewise, since any coordinate can be decreased towards
zero by deleting that vertex from some fraction of the sets.
With $a=x-y\ge0$, minimizing distance along segments from $y$ gives
$a\cdot z\le a\cdot y<a\cdot x$ for every point $z$ of the hull,
contrary to \eqref{eq:weighted}. A convex combination for $x$ scaled
by $W^2$ gives the required coloring.

\section*{Finite verification}

The accompanying program \texttt{verify.py} gives a separate check
of \eqref{eq:weighted} through order seven. By homogeneity we may assume
$\alpha_a(G)\le1$ and $\omega_b(G)\le1$. Singleton constraints give compact
polytopes. By linearity in $a$ and then convexity in $b$, a maximum
is attained at a pair of polytope vertices. If either vector has a zero entry,
deleting that graph vertex preserves the objective and both restricted
vectors remain feasible. Induction on the order therefore leaves only
strictly positive pairs to test. At a positive vertex the tight
maximal-set constraints span the ambient space, since otherwise a
small perturbation in both directions would be possible.

Using rational arithmetic, the program enumerates full-rank systems
of these constraints. Among the 873 $P_5$-free isomorphism types
through order seven, including the empty graph, only four pairs
require evaluation on nonempty graphs. The program also checks
fractional colorings on selected rational inputs by summing the
weights of the final stable sets. The proofs above are independent
of these computations.

\subsection*{Formalization}

The accompanying Lean~4 archive proves the two theorems and four
lemmas as numbered. It uses the original parameters in
Lemma~\ref{lem:ramsey} and Theorem~\ref{thm:sharp}. The prescribed
coverages, refined inequality and equality cases, improved estimates, application
of Kim's bound and Section~\ref{sec:converse} are proved here on paper.
The archive gives the statement map and verification records.

\section*{Author contributions and use of AI}

Peiwei Wu and Qian Peng conceived the research program, shaped the mathematical framework and proof strategy, reviewed and revised the manuscript and the Lean~4 formalization scope, and take responsibility for the content of the paper. AI assistants (Antigravity and Codex) contributed to proof exploration, Lean~4 formalization, verification scripting, and manuscript drafting.

\end{document}